\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,fancyhdr,enumitem,array}
\usepackage[unicode,colorlinks=true,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{162F42}
\definecolor{green}{HTML}{00625A}
\definecolor{slate}{HTML}{495F70}
\hypersetup{urlcolor=green,linkcolor=green,citecolor=green,
pdftitle={Galois conjugation and charge discriminants of Calabi--Yau attractors},
pdfauthor={Christopher D. Long},
pdfsubject={Moore's attractor conjectures. Paper II}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\OO}{\mathcal O}
\newcommand{\DD}{\mathcal D}
\newcommand{\bb}{\mathfrak b}
\newcommand{\pp}{\mathfrak p}
\newcommand{\tf}{\mathrm{free}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\Km}{Km}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\art}{art}

\setlist{leftmargin=1.7em,topsep=.3em,itemsep=.35em,parsep=0pt}
\title{Galois conjugation and charge discriminants\\[2pt]of Calabi--Yau attractors}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{\small Paper II\quad$\cdot$\quad 14 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
Does the Galois conjugate of an attractor admit a charge of the same
discriminant? For a K3 surface times an elliptic curve and for its
free Enriques quotient we express every attainable discriminant
in terms of ideal norms in a quadratic order. Conjugation over the
CM field multiplies the governing ideal class by a cube. The rational
charge rank is invariant, but the least absolute discriminant can
increase from $20$ to $80$ in both families. We classify the Galois
orbits of unmarked product pairs, allowing unequal conductors.
On the free quotient we determine the integral pullback in degree three
and classify the possible column lattices as the involution varies.
For Kummer surfaces of Picard rank 20, full descent of the
transcendental lattice is possible except for the lattice $A_2(2)$.
\end{abstract}

\section{The fixed-discriminant question}\label{intro}
Let $E$ be an elliptic curve with complex multiplication. Its conjugates
over the CM field are indexed by ideal classes of its endomorphism order. An attractor on $S\times E$ also specifies a K3 surface
$S$. When a field automorphism changes the elliptic curve $E$, it can
change $S$ as well. Which discriminants of integral charges still occur
on the resulting threefold?

Moore \cite[\S13.1, after (13.2)]{Moore} passes from the permutation of
$j$-invariants to a fixed-discriminant assertion about attractor moduli.
The shorter account \cite[\S7]{Short} discusses a permutation at fixed entropy for extended supersymmetry. His later discussion \cite[\S3.5.6]{Lectures} asks for the full Galois
orbit. The fixed-discriminant assertion also appears just before Question~2.6 of
\cite{BKOR}. We examine the geometric interpretation in which one
conjugates both factors and asks for the existence of \emph{some}
integral charge of the original discriminant on the conjugate.
Even this existence assertion fails. The permutation of elliptic
$j$-invariants remains valid. We extend the geometric question to
free Enriques quotients. The initial product example, an obstruction
by transfer on a quotient and the maximal-order criterion were
given in the preliminary notes \cite[\S\S5--7 and 17]{Notes}.

We use the integral Betti group modulo torsion, denoted by a subscript
$\tf$. For a smooth projective threefold $X$ with $h^{3,0}=1$ define
\[
  \Gamma(X)=H^3(X,\Z)_{\tf}\cap
             \big(H^{3,0}(X)\oplus H^{0,3}(X)\big).
\]
The intersection is in complex cohomology. A nonzero element is an
attractor charge. This is the cohomological
sector of \cite[(2.26), (2.28)--(2.29), (2.38)]{Moore}. Moore
assumes unit D3 charge there and also considers a larger physical
lattice in the product case \cite[after (3.3)]{Moore}. We compare
the attainable values without identifying
the integral Betti groups of conjugates.

\subsection{The product case}
For $X=S\times E$ write a charge as $p\otimes e+q\otimes e'$ in an
integral basis of $H^1(E,\Z)$. Put
\begin{equation}\label{discr}
 \Delta=(p\cdot q)^2-p^2q^2,\qquad
 \DD(X)=\{\Delta(\gamma):0\ne\gamma\in\Gamma(X)\}.
\end{equation}
We use the K3 intersection form as in \cite[(3.3)--(3.5)]{Moore}.
The factor four in \cite[(2.9)]{BKOR} gives the same value on columns
divided by $\sqrt2$, as in their Example 2.7. The determinant
is independent of the elliptic basis. Write $T_S=\NS(S)^\perp$ in
$H^2(S,\Z)$. A K3 surface of Picard rank 20 is called singular in the
classical terminology. It is smooth.

\begin{theorem}\label{first}
Suppose $S$ is singular, $D=-\det T_S$ is fundamental,
$K=\Q(\sqrt D)$ and $\End(E)=\OO_K$. Take models over $\Qbar$.
Assume $D\in\DD(X)$. Let $c\in G=\Pic(\OO_K)$ be the class by which
$\sigma\in\Gal(\Qbar/K)$ multiplies elliptic period ideals.
Then
\[
 D\in\DD(X^\sigma)\quad\Longleftrightarrow\quad
 \DD(X^\sigma)=\DD(X)\quad\Longleftrightarrow\quad c^3=1 .
\]
Of the $|G|$ distinct conjugate pairs over $K$, exactly $|G[3]|$
retain $D$. Otherwise infinitely many discriminants distinguish the
sets, even on primitive charges.
\end{theorem}

For example, start with principal period ideals and take $c$ to be
the class of a prime above 2. The numbers below are the minima of
$|\Delta|$. The middle numerical column changes only the elliptic
factor. It provides a check on the exponent in the last column.
\begin{center}
\begin{tabular}{@{}rcrrr@{}}
\toprule
$D$ & $G$ & Original & Elliptic factor alone & Both factors \\
\midrule
$-20$ & $C_2$ & 20 & 80 & 80 \\
$-23$ & $C_3$ & 23 & 92 & 23 \\
$-47$ & $C_5$ & 47 & 188 & 423 \\
\bottomrule
\end{tabular}
\end{center}
At $-20$ the two calculations agree because $c^2=1$.
At $-23$ the two geometric changes cancel at the level of the
discriminant set. Section~\ref{examples} derives all three rows.

\subsection{The free quotient}
Let $\iota$ be a fixed-point-free involution on $S$ and set
\[
 B=S/\iota,\qquad Y=(S\times E)/\langle(\iota,[-1])\rangle .
\]
The Enriques threefold $Y$ of \cite[\S2]{FHSV} has trivial canonical bundle and
$h^{1,0}=h^{2,0}=0$. The product itself has both numbers positive.
For $Y$ we use one quarter of \eqref{discr} on the pulled-back columns,
as dictated by the degree of the cover. The integral constraint on these
columns matters.

\begin{theorem}\label{introY}
There is a free quotient $Y$ as above and an automorphism
$\sigma$ fixing $\Q(\sqrt{-5})$ such that both charge lattices have
rank two and
\[
 \min_{d\in\DD(Y)}|d|=20,\qquad
 \min_{d\in\DD(Y^\sigma)}|d|=80.
\]
The discriminants are intrinsic to the respective threefolds.
\end{theorem}

We give the integral lattice in \S\ref{descent}, the norm formula in
\S\ref{norms} and the Galois action in \S\ref{cm}. Section~\ref{orbits}
proves Theorem~\ref{first} and its unequal-conductor extension.
Section~\ref{lieberman} constructs the examples for Theorem~\ref{introY}.
Section~\ref{classify} determines all the column
lattices as the involution varies. For a Kummer surface of Picard
rank 20, full descent of the transcendental lattice is possible
with one exception, $A_2(2)$ of determinant 12. No transcendence
hypothesis enters.

\subsection{Relation to the literature}
Our results concern integral charges in the extreme Hodge plane.
We do not assume that every such charge gives a stable physical state.
The period-plane calculation is already present in
\cite[\S4]{Moore}. For the K3 factor we use the integral
Shioda--Inose correspondences in Shimada, who also gives the square action
on oriented K3 classes at fundamental discriminant
\cite[\S6.6, after (6.6.2)]{Shimada}.
Sch\"utt \cite[(7)]{Schutt} exhibits the square in the action on
the associated abelian surface. Laface \cite[Theorems 4.1 and 5.4]{Laface}
computes the corresponding K3 fields of moduli. Rizov
\cite[\S\S3.5--3.7, diagram (18)]{Rizov} already transports the
Shioda--Inose diagram on rational transcendental spaces. Valloni
\cite[Definition 4.2 and Theorem 8.1]{Valloni} treats CM with
endomorphism-stable Brauer level on principal K3 surfaces. The level
here need not be stable. For example, at an inert 2, a line in the
residue field $\F_4$ is never stable under $\F_4$-multiplication. Our question is
how that square combines with the elliptic action \emph{on the set of
integral charges}, including a possible condition at 2.

Narbonne \cite{Narbonne} gives the power law for the auxiliary CM
product, and Kani \cite{Kani} computes the degree form between CM
elliptic curves. We use both viewpoints. For the free quotient the
surface calculation of Huryn and Newman \cite{HN} identifies the
extra congruence on each column for the Lieberman involutions.
Skorobogatov and Valloni \cite[Theorem A]{SV} already realize every
nonzero Brauer character on a Kummer surface. In
\S\ref{classify} we determine when the zero character occurs at
Picard rank 20 by constructing the embedding explicitly.

Products of three ideal classes and three-torsion already occur in
Bhargava's higher composition laws \cite[Theorems 11--13 and
Corollaries 14--15]{Bhargava}. For black-hole applications see
\cite{GKT,Banerjee,BDM}, especially \cite[Theorem 11 and (2.89)]{BDM}
on triply symmetric cubes. In our problem the three elliptic lattices
can be different. The cube arises because the same automorphism acts
on all three. We vary the charge on a fixed geometry before comparing
geometries. Moore's ideal norms for masses in \cite[\S5]{Moore} concern
a different observable. We make no identification of the full
string-theoretic charge lattice, count of U-duality orbits, or
microscopic BPS degeneracies.
\section{The integral lattice on the free quotient}\label{descent}
Write $r:S\to B$ and $\pi:S\times E\to Y$ for the two double
covers, and $u:Y\to B$ for the elliptic fibration. All unmarked
cohomology groups in this section have integer coefficients. Put
\[
 N=H^2(S)^{\iota=-1},\qquad
 M=\ker\big(r_*:H^2(S)\longrightarrow H^2(B)\big).
\]
Here $r_*$ is the integral trace. Its value on $N$ can be nonzero
torsion. This is the reason that rational invariants alone do not
determine the answer.

\begin{proposition}\label{descentprop}
The pullback $\pi^*$ identifies $H^3(Y)_{\tf}$ with
$M\otimes H^1(E)$ inside $N\otimes H^1(E)$. The index there is
four. On $M$ the form $(v,w)\mapsto(v\cdot w)/2$ is odd unimodular
of signature $(2,10)$. The cup form downstairs is its tensor product
with the alternating elliptic pairing.
\end{proposition}

\begin{proof}
Let $\mathcal L$ be the sign local system on $B$. In the sequence
\[
 0\longrightarrow\mathcal L\longrightarrow r_*\Z
 \xrightarrow{\ \mathrm{sum}\ }\Z\longrightarrow0
\]
the first map on a split fiber is $a\mapsto(a,-a)$. Since
$H^1(B)=0$, cohomology identifies $H^2(B,\mathcal L)$ with $M$.
Pullback doubles its pairing. This is the twisted lattice of
Mukai \cite[\S1]{Mukai}. For clarity, in Beauville's decomposition
\cite[\S5.1, Proposition 5.3 and Corollary 5.5]{Beauville},
write $W=U\oplus E_8(-1)$ and $H^2(S)=W\oplus W\oplus U$,
where $U$ has hyperbolic basis $s,t$. The involution exchanges
the first two factors and negates the third. Then
\begin{align*}
 N&=\{(z,-z,xs+yt):z\in W,\ x,y\in\Z\},\\
 M&=\{(z,-z,xs+yt)\in N:x\equiv y\pmod2\}.
\end{align*}
Indeed $r^*r_*=1+\iota^*$ and every anti-diagonal vector is a difference
$z'-\iota^*z'$, with zero trace. The trace on the final $U$ has kernel
modulo 2 spanned by $s+t$. The halved form on $M$ is
$W\oplus\langle 1\rangle\oplus\langle-1\rangle$, using $s+t,s-t$.
We will also use the equivalent test
\begin{equation}\label{mod2}
 v\in M\quad\Longleftrightarrow\quad
 v\in N\ \text{ and }\ v\bmod 2\in r^*H^2(B,\F_2).
\end{equation}

Write $E=\C/\Lambda$. The universal cover $S\times\C$ gives
$\pi_1(Y)=\Lambda\rtimes\{\pm1\}$, with the negative element
acting by inversion, as in \cite[(7)]{Aspinwall}. For $\lambda\in H^1(E)=\Hom(\Lambda,\Z)$
the crossed homomorphism
\[
 (v,\epsilon)\longmapsto\lambda(v)
\]
defines a class in $H^1(Y,u^*\mathcal L)$ whose restriction to the
product cover is $\lambda$. Cup with pullbacks of classes in
$H^2(B,\mathcal L)$, using $\mathcal L^{\otimes2}=\Z$.
The resulting classes pull back to the indicated simple tensors.
Cup products can be calculated upstairs and divided by two. Thus
their lattice downstairs is unimodular. It has full rank since
transfer over $\Q$ gives $N_\Q\otimes H^1(E,\Q)$.
A full-rank unimodular sublattice in an integral lattice is the whole
lattice. Finally $[N:M]=2$ in each of the two columns.
\end{proof}

Aspinwall \cite[\S2, Fig.~1 and discussion following (8)]{Aspinwall} already analyzes
the covering spectral sequence, including the differential
on invariant third cohomology. The index four in
Proposition~\ref{descentprop} concerns pullback. For comparison,
push forward invariant third homology modulo torsion. Under
Poincar\'e duality and then pullback, its image is
$2N\otimes H^1(E)$ since $\pi^*\pi_*$ is the sum of the two deck
actions. Its free index downstairs is $[M:2N]^2=2^{22}$. Thus
the group in the $H_3$ row of \cite[(8)]{Aspinwall} cannot be
read as the quotient by that integral image.
The torsion in $H^3(Y)$ is $\Z/2$ by
\cite[\S3.3 and Theorem 3.16]{HK}. It plays no role in the definition
of a nonzero charge in the real plane.

If $\pi^*\gamma=p\otimes e+q\otimes e'$, set
\begin{equation}\label{deltaY}
 \Delta_Y(\gamma)=\frac{(p\cdot q)^2-p^2q^2}{4}.
\end{equation}
This is the negative Gram determinant for the halved pairing.
We write $\DD(Y)$ for the corresponding set on nonzero charges.

\subsection{Charge conventions and the central charge}
The factor $1/4$ agrees with Moore \cite[(3.6)]{Moore}.
There is a difference in the integral columns. His $II_{10,2}(2)$
is even after halving, as is the corresponding unscaled lattice in
\cite[\S7.1.1, (7.2)--(7.3)]{ADJM}. Our $s+t$ has square one
after halving. This distinction is compatible with the period group.
Allcock \cite[Lemma 1 and Theorem 2]{Allcock} identifies the
orthogonal groups of $N$ and of the odd lattice obtained by
halving $M$. In particular the action of $\mathrm O(N)$ in the
Enriques period description \cite[(4.2)--(4.3)]{HM} preserves $M$.

There are two useful checks against other physical conventions.
In the heterotic description \cite[\S4.3, (4.12)--(4.14)]{DDMP},
choose signs as in $W$ and write the shift as $(s+t)/2$.
The union of the two electric sectors is then
\[
 \tfrac12 W\ \oplus\ \big(U+\Z(s+t)/2\big)
   =\tfrac12 M=M^\vee
\]
inside $N_\Q$, with the form of $N$ and with $W$ denoting the
underlying group of $W(2)$. Doubling the form on this dual gives
our halved lattice via $v\mapsto v/2$. This comparison of electric
lattices leaves open the identification of the full electric and
magnetic charges. For the same threefold Brunner, Distler and
Mahajan \cite[\S\S6.1--6.3, (6.5), (6.7), (6.11)]{Brunner} discuss
the free part of $K^1$ and its pairing. Read literally in a full
integral basis, their matrix $(-2C\oplus\sigma_1)\otimes i\sigma_2$
has absolute determinant $2^{20}$ since $C$ is unimodular.
Poincar\'e duality requires determinant one on $H^3(Y)_{\tf}$.
Proposition~\ref{descentprop} supplies the integral basis condition
needed for that pairing.

\begin{lemma}\label{intrinsic}
The function \eqref{deltaY} is preserved by isomorphisms of the
threefolds, without a choice of presentation. On the real extreme plane,
for either geometry and a holomorphic volume form $\Omega$,
\begin{equation}\label{physical}
 \Delta=-\mathcal Z_X(\gamma)^2,\qquad
 \mathcal Z_X(\gamma)=
 \frac{|\int_X\Omega\wedge\gamma|^2}{i\int_X\Omega\wedge\bar\Omega}.
\end{equation}
In particular the attainable set is invariant under integral Hodge
isomorphisms preserving the cup form.
\end{lemma}
\begin{proof}
In $\pi_1(Y)$ the identity and the elements of infinite order are
exactly the translations. This subgroup is characteristic, so every
isomorphism lifts to the product covers. On a product the projection
to the elliptic factor is the Albanese morphism up to translation.
Restriction to a fiber identifies
$H^2(S\times E)/H^2(E)$ with $H^2(S)$ and recovers its intersection
pairing. Cup with $H^1(E)$ gives the K\"unneth isomorphism to $H^3$
since $H^1(S)=H^3(S)=0$ and $H^3(E)=0$. These descriptions are
functorial. Changing the lift by the deck transformation fixes the
pulled-back charges.

For \eqref{physical} use the squared central charge normalization
of \cite[(2.35), (3.1), (3.5)--(3.6)]{Moore}.
Take $\int_E e\wedge e'=1$ and write the elliptic form as
$e+\tau e'$ with $b=\Im\tau>0$. For a nonzero charge the K3 line
is spanned by $q-\bar\tau p$, by taking the real part of a multiple
of the product form. Isotropy gives
$p\cdot q=(\Re\tau)p^2$ and $q^2=|\tau|^2p^2$. With
$\Omega=(q-\bar\tau p)\otimes(e+\tau e')$ upstairs we find
\[
 \int\Omega\wedge\gamma=2b^2p^2,\qquad
 i\int\Omega\wedge\bar\Omega=4b^3p^2.
\]
Thus $\mathcal Z=b p^2$ upstairs. Each integral is divided by two
on the quotient, so $\mathcal Z$ is halved there. This proves
\eqref{physical}, which is independent of the scale of $\Omega$.
\end{proof}
For the moduli interpretation of these threefolds see
\cite[Theorem 13.2]{FLY}.

\subsection{Which columns can occur?}
For a product put $L=T_S$, with its usual form. For a quotient put
\begin{equation}\label{L}
 L=T_S\cap M,\qquad (v,w)_L=\tfrac12 v\cdot w.
\end{equation}
We use $L$ only when $\rho(S)=20$. The involution negates the
holomorphic two-form, since $B$ has no such form. Hence $T_S\subset N$
in this case and $[T_S:L]\le 2$. The same sign shows that the product
volume form descends to $Y$ and that the holomorphic one- and
two-forms have no invariants.

\begin{proposition}\label{rank}
For either geometry we have the equivalences
\[
 \Gamma\ne 0\ \Longleftrightarrow\ \operatorname{rank}\Gamma=2\ \Longleftrightarrow\quad
 \rho(S)=20\ \text{ and }\ \End^0(E)=\Q(\sqrt{-\det T_S}).
\]
They are invariant under geometric conjugation. In rank two the
charges are exactly the elements of $L\otimes H^1(E)$ in the
extreme plane, using pullback in the quotient case. For a nonzero
charge put $n=[L:\Z p+\Z q]$. Then
\begin{equation}\label{index}
 \Delta=-\det(L)\,n^2 .
\end{equation}
\end{proposition}
\begin{proof}
Over $\Q$ we may work on the cover. Write a product three-form as
$\omega\otimes(e+\tau e')$ with $\Im\tau>0$. A nonzero rational
charge has columns $\Re(a\omega),\Re(a\tau\omega)$ for some
$a\in\C^\times$. They are independent and span the real plane
of $\omega$. Its orthogonal complement is rational of type $(1,1)$,
so Lefschetz's theorem gives $\rho(S)=20$. In a rational basis of
$T_S$, scale $\omega$ to have coordinates $(\lambda,1)$.
Isotropy implies $\Q(\lambda)=K=\Q(\sqrt{-\det T_S})$.
If $\Re z$ and $\Re(z\lambda)$ are rational, then $z\in K$,
as one sees by writing $z$ in the real basis $1,\lambda$ of $\C$.
Apply this to $a$ and $a\tau$ after rescaling. Thus $\tau\in K$.
Conversely, a volume vector with entries in $K$ and its conjugate
give a rational plane by taking traces. Clearing denominators gives
rank two.

The geometric N\'eron--Severi lattice is preserved by conjugation.
Unimodularity gives $\det T_S=|\det\NS(S)|$. The elliptic endomorphism
algebra is also preserved. Finally $T_S$ is primitive in $H^2(S)$,
so Proposition~\ref{descentprop} gives exactly the asserted integral
columns. Taking Gram determinants gives \eqref{index}.
\end{proof}
\section{Charges and norms of ideals}\label{norms}
Assume henceforth that the rank is two. Write $D_K$ for the
fundamental discriminant of $K$, $\OO_f=\Z+f\OO_K$,
$G_f=\Pic(\OO_f)$ and $d_f=f^2D_K$. Ideals of a specified order
in class-group statements are always invertible. We use $N_f$ for
the absolute covolume relative to $\OO_f$ and $N$ for the field norm.

\subsection{Two period lattices}
For an integral lattice $V$ with a vector $\xi\in V\otimes K$
whose coefficients span $K$ over $\Q$, define
\[
 V^*=\Hom(V,\Z),\qquad P(V,\xi)=\{\ell(\xi):\ell\in V^*\}.
\]
For the holomorphic two- and one-forms scaled into $K$, put
\[
 I=P(L,\omega),\qquad J=P(H^1(E),\eta).
\]
Their homothety classes are independent of scaling. The dual here is
the full linear dual. Evaluating the form only on vectors paired
with $L$ by its intersection matrix could change the lattice.
In particular, replacing $T_S$ by an index-two sublattice enlarges
its coefficient lattice by index two.

Any lattice in $K$ is invertible in its multiplier order.
Indeed, after scaling it has the form $\Z+\tau\Z$ with $\Im\tau>0$,
where $a\tau^2+b\tau+c=0$ is primitive and $a>0$. A multiplier
$r+s\tau$ has $r,s\in\Z$ and $a\mid sb,sc$, hence $a\mid s$.
Thus the order is $\Z+\Z a\tau$ of discriminant $b^2-4ac$.
The product of the lattice with its conjugate, multiplied by $a$,
is precisely this order, by coprimality.

Let $f,g$ be the conductors of $I,J$, respectively. Define
\begin{equation}\label{data}
 h=\gcd(f,g),\qquad k=fg/h^2,\qquad P=IJ,\qquad A=[P]\in G_h .
\end{equation}
Here $P$ means the span of products. Indeed, locally at every rational
prime the two ideals have generators $\alpha,\beta$ over their orders
and the two orders are nested. The product is generated by
$\alpha\beta$ over $\OO_h$ locally. Thus
$N_h(P)=N_f(I)N_g(J)$ by local determinants.

\begin{theorem}\label{normformula}
For either geometry the attainable set is
\begin{equation}\label{spec}
 \DD=\big\{-\det(L)\,k^2 N_h(\bb)^2:
      0\ne\bb\subseteq\OO_h,\ [\bb]=A\big\}.
\end{equation}
Before taking any quotient by symmetries, each such ideal accounts
for $|\OO_h^\times|$ charges. A charge is primitive as an integral
vector precisely when its ideal is contained in no $r\OO_h$ with
integer $r>1$. Its two columns span $L$ precisely when $f=g$ and
$\bb=\OO_h$.
\end{theorem}
\begin{proof}
Write $\omega_i,\eta_j$ for the coordinates in integral bases. The
rational extreme plane consists of the matrices
\begin{equation}\label{trace}
 C(z)_{ij}=\Tr_{K/\Q}(z\omega_i\eta_j),\qquad z\in K .
\end{equation}
They lie in that plane, and trace nondegeneracy gives dimension two.
For a lattice $V\subset K$ set
$V^\vee=\{u\in K:\Tr(uV)\subseteq\Z\}$.
Integrality is equivalent to $zJ\subseteq I^\vee$, or
$\Tr(zP)\subseteq\Z$. As $P$ is an $\OO_h$-module and
$\OO_h^\vee=(\sqrt{d_h})^{-1}\OO_h$ by the trace matrix of a
quadratic basis, this says exactly that
\[
 \bb=z\sqrt{d_h}\,P\subseteq\OO_h .
\]
For $z\ne0$ the columns give the coordinates of $zJ$ in the dual basis
to the $\omega_i$. Taking the absolute determinant of the trace
pairing, first in an integral basis of $\OO_K$ and then in our two
lattices, gives
\begin{align}
 n=|\det C(z)|&=[I^\vee:zJ]
  =|D_K|fg\,N_f(I)N_g(J)N(z)\notag\\
 &=k N_h(\bb).\label{n}
\end{align}
This proves \eqref{spec} by \eqref{index}. Every integral invertible
ideal of class $A$ arises by scaling $P$, with the scalars differing
by units. Explicitly $u=z\sqrt{d_h}$ identifies $\Gamma$ with
$P^{-1}$, and $uP\subseteq r\OO_h$ means $u\in rP^{-1}$.
Intersection with a rational plane is saturated. On a quotient
primitivity is thus taken downstairs, even if the pullback is divisible
upstairs. The final assertion
follows from \eqref{n}.
\end{proof}

Equivalently, $z$ defines a holomorphic homomorphism
$\C/J\to\C/I^\vee$ and $n$ is its degree. The factor
$k=\operatorname{lcm}(f,g)/\gcd(f,g)$ is exactly the one in
Kani's degree-form calculation
\cite[Proposition 40, (74)--(76) and Corollary 42, (79)]{Kani}.
The trace calculation fixes which ideal class to use for the
holomorphic lines and which sublattice to use on a quotient.

\paragraph{Three notions of primitivity.}
As in \cite[\S3.2.2, note 12]{Moore}, distinguish a primitive vector,
a primitive span and a primitive binary form. On a product the
index $n$ is the gcd of the coordinates of $p\wedge q$ in the
ambient K3 lattice, since $T_S$ is primitive. Compare the torsion
invariant in \cite[(2)--(5)]{BS} and \cite[(2.29)]{BDM}. For the Gram matrix
\eqref{gram} below, the form $[p^2/2,-p\cdot q,q^2/2]$ has content
\[
 m f n/g=m(f/h)^2N_h(\bb).
\]
Indeed its polynomial vanishes at $\tau$ by isotropy, and its
discriminant is $m^2 f^2 n^2D_K$. The primitive polynomial has
discriminant $g^2D_K$. When $-\det T_S$ is fundamental and $n=1$
all three primitivity conditions therefore hold.

\begin{lemma}\label{prime}
For a fixed order $\OO_h$, two classes $A,A'$ give the same set
of integral invertible ideal norms if and only if $A'=A^{\pm1}$.
Otherwise infinitely many prime norms distinguish them. The same
criterion holds with the restriction for primitive charges.
\end{lemma}
\begin{proof}
Ideal conjugation preserves norms and inverts classes. In the other
direction, apply Chebotarev over $K$ in the ring class field of
$\OO_h$. Every class contains primes of degree one avoiding $hD_K$,
indeed infinitely many, since degree-two primes have density zero
among primes of $K$. Contract to the order away from its conductor.
There are just two ideals of that prime norm, in inverse classes.
They cannot lie in $r\OO_h$ for $r>1$. See also
\cite[Proposition 2.4 and Remarks 2.5--2.6]{Voight}.
\end{proof}

\subsection{Comparison between different orders}
The preceding lemma suffices for conjugates. There is also a precise
answer when comparing two arbitrary geometries in our families.
Define the positive rational number
\[
 b_X=k\sqrt{\det(L)/|D_K|}.
\]
Rationality follows from $K=\Q(\sqrt{-\det T_S})$ and the square
factor $[T_S:L]^2/4$ in the quotient case.

\begin{corollary}\label{different}
Two nonempty sets \eqref{spec} are equal exactly when $K$ and
$b_X$ agree and one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The common-order conductors $h$ coincide and the classes agree
up to inversion.
\item $K=\Q(\sqrt{-3})$ and the two conductors $h$ are $1$ and $2$.
\end{enumerate}
For equality on primitive charges only \textup{(i)} occurs.
\end{corollary}
\begin{proof}
Each discriminant determines $K$ by its square class. The numbers
$\sqrt{\Delta/D_K}$ are $b_X$ times the nonzero values of the primitive
positive binary form $N(u)/N_h(P^{-1})$ on $u\in P^{-1}$.
Indeed $uP$ runs over the ideals of class $A$. The form has
discriminant $d_h$ by the quadratic basis calculation above, and its
values have gcd one. Hence the additive subgroup they generate after
scaling determines $b_X$. Primitivity means using coprime coordinates,
which still include the three tests $(1,0),(0,1),(1,1)$ for content.
Apply the positive definite value-set classification of Delone and
Watson and the coprime-value result, as given in
\cite[Theorem 1.1 and Corollary 1.12]{FK}. Apart from integral
equivalence, the sole primitive pair of forms with equal full value
sets is $x^2+xy+y^2$ and $x^2+3y^2$. Their orders have discriminants
$-3,-12$, both of class number one. The value $4$ distinguishes
their primitive value sets. For a common order use Lemma~\ref{prime}.
\end{proof}
Both exceptional forms occur. Take $J=I$ principal in each order.
Use the K3 Gram matrices
$2\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$ and
$\operatorname{diag}(2,6)$, respectively. Both have determinant $12$
and $b_X=2$.
\section{Simultaneous geometric conjugation}\label{cm}
Take the varieties and the involution, when present, over $\Qbar$.
For $\sigma\in\Gal(\Qbar/K)$ choose a finite id\`ele $t$ of $K$ with
$\art_K(t)=\sigma|_{K^{\rm ab}}$.
In Milne's convention \cite[\S9, p.~76 and \S10, p.~88]{Milne}
the finite reciprocity map is surjective for $K$, and a uniformizer gives
inverse arithmetic Frobenius in unramified quotients. Thus the finite
part of the id\`ele in \cite[Theorem 2]{Schutt} can be taken to be
$t^{-1}$. Write $tV$ for the
lattice with completion $t\widehat V$, and set $c_j=[t\OO_j]\in G_j$.

\begin{theorem}\label{cube}
For both products and free quotients, $\det(L), f,g$ are invariant
under conjugation. For each $(\sigma,t)$ there are compatible scalings of the periods with
\begin{equation}\label{transport}
 I_\sigma=t^2 I,\qquad J_\sigma=tJ,\qquad A_\sigma=c_h^3 A .
\end{equation}
Complex conjugation inverts the ideal classes.
\end{theorem}

The conductor $f$ belongs to the actual column lattice $L$. On a
quotient it can differ from the conductor for $T_S$. A class-group
calculation for $T_S$ alone would leave a question at the prime 2.
We give the argument with integral completions. The period
identifications depend on the chosen pair $(\sigma,t)$. Two lifts differ by a principal factor by
\cite[Proposition 9.9]{Milne} for this CM type, so the class statement
is independent of the lift.

\subsection{The elliptic and K3 input}
For an elliptic curve $F=\C/\Lambda$ with $\Lambda\subset K$, the
main theorem of complex multiplication permits a uniformization
$F^\sigma=\C/(t\Lambda)$ in which transport on completed homology is
multiplication by $t$. Indeed the CM type is the given embedding of
$K$ and the reflex norm is the identity. In
\cite[Theorems 9.10 and 9.17]{Milne} the action on the rational
finite Tate module is $x\mapsto\alpha(tx)$ for a $K$-linear
quasi-isogeny $\alpha$. Use the target rational homology basis
obtained by $\alpha$. In these coordinates the action is $t$, and
it identifies the full Tate lattices. Here
$\widehat\Lambda=\varprojlim_n F[n]$ by $v\mapsto v/n$ modulo
$\Lambda$. This gives the assertion including nonmaximal orders
and specifies the action on level structures. The cover
$[n]:F\to F$ identifies $H^1_{\mathrm{\acute et}}(F,\Z/n)$ with
$\Hom(F[n],\Z/n)$ functorially. Its analytic monodromy takes
$\lambda$ to $\lambda/n\bmod\Lambda$. Thus Tate transport is dual
to untwisted cohomological transport, including at 2.

For the K3 surface choose an oriented basis $t_1,t_2$ of $T_S$ with
Gram matrix
\begin{equation}\label{gram}
 m\begin{pmatrix}2a&b\\ b&2c\end{pmatrix},\quad
 m>0,\quad\gcd(a,b,c)=1,\quad d=b^2-4ac=f_S^2D_K.
\end{equation}
Take the orientation of \cite[before Theorem 1.0.5]{Shimada}, so
$\Im((t_1,\omega)/(t_2,\omega))>0$. Since the Gram matrix acts on the
upper half-plane by a fractional transformation of positive determinant,
isotropy gives
\[
 \omega\sim\tau_0t_1+t_2,\qquad
 \tau_0=\frac{-b+\sqrt d}{2a},\qquad \Im\sqrt d>0 .
\]
The coefficient lattice of $T_S$ is homothetic to $\Z+\Z\tau_0$. Set
\[
 F_1=\C/(\Z+\Z\tau_0),\qquad
 F_2=\C/(\Z+\Z m(a\tau_0+b)),\qquad V=F_1\times F_2.
\]
These are the Shioda--Mitani moduli \cite{SM} as stated in \cite[(6.4.1), Proposition 6.4.1]{Shimada}
for the full matrix \eqref{gram}. The second lattice is $\OO_{mf_S}$.

The construction of Shioda and Inose \cite{SI} gives the following
comparison. The diagram of
\cite[Propositions 6.3.2--6.3.3 and \S6.5]{Shimada}
exists over a finite extension and identifies the transcendental
lattices of its K3 surface and $V$ by an integral Hodge isometry
at \emph{every} embedding. The oriented classification
\cite[Theorem 1.0.5]{Shimada} identifies the K3 surface with $S$.
The isomorphism can be taken over $\Qbar$ by specializing a model of
an isomorphism and its inverse over a finitely generated
$\Qbar$-algebra. We may thus conjugate the entire diagram. These
steps precede the fundamental-discriminant restriction in
\cite[Corollary 6.4.3]{Shimada}.

\subsection{Remembering the integral restriction}
\begin{lemma}\label{level}
Suppose $L\subset T_S$ is a finite-index sublattice whose completions
are carried to the corresponding sublattices of $T_{S^\sigma}$ by
integral untwisted \'etale transport. In compatible scalings the
action on the completed coefficient lattices is multiplication by
$t^2$.
\end{lemma}
\begin{proof}
Extend $\sigma$ to $\C$. Denote by $g_Z$ the forward map from
$H^2(Z,\Z_\ell)$ to $H^2(Z^\sigma,\Z_\ell)$ obtained by pullback
along $Z^\sigma\to Z$ with untwisted finite \'etale coefficients,
singular comparison and inverse limits. On our smooth projective
varieties over $\Qbar$ this is independent of the extension
\cite[Corollary 17.8(b), \S19, Theorem 21.1 and \S22]{Etale}.
For $Z=S,V$ the intersection of the kernels of restriction to the
normalizations of irreducible curves is $T_Z\otimes\Z_\ell$.
Indeed each restriction measures intersection number and finitely
many curve classes span $\NS(Z)$. Conjugation carries the curves
and their normalizations bijectively to those of the target.

As in the rational comparison of \cite[diagram (18)]{Rizov},
write $b_Z:\widetilde Z\to Z$ for the blowup and
$d_Z:\widetilde Z\to W_0=\Km(V)$ for the double cover in the
diagram. On transcendental cohomology
$B_Z=d_{Z*}b_Z^*$ is an integral isomorphism multiplying the form
by two \cite[Propositions 4.4.1 and 5.2.1]{Shimada}. The blowup
classes are algebraic. By the projection formula and the degree,
\[
 B_Z^{-1}=\tfrac12 (b_Z^*)^{-1}d_Z^*
 \quad\text{on the rational transcendental spaces}.
\]
Functoriality of pullback over $\Q_\ell$ therefore gives
$g_{W_0} B_Z=B_{Z^\sigma}g_Z$. Both sides are integral at every
embedding. Since $B_S,B_V$ are integral isomorphisms, so too is
$B_V^{-1}B_S$, compatibly with transport even at 2.

Write $\Lambda_i=H_1(F_i,\Z)$ in the chosen uniformizations.
The restriction map
\begin{equation}\label{restriction}
 \Lambda_1\otimes\Lambda_2\longrightarrow T_V^*
\end{equation}
is onto. Indeed $T_V$ is primitive in $H^2(V,\Z)$, so the entire
linear dual surjects, and the other homology summands vanish on
$T_V$ since $T_{V,\C}=H^{2,0}\oplus H^{0,2}$. Evaluation at the
product two-form identifies \eqref{restriction} with multiplication
onto $\Lambda_1\Lambda_2$. Evaluation is injective because a rational functional killing the
holomorphic line kills its conjugate as well. Denote evaluation by
$e_V$, the map \eqref{restriction} by $r_V$, and forward transport
of linear forms by $g_V^\vee(\lambda)=\lambda\circ g_V^{-1}$.
For $v,w$ in the respective $\ell$-adic homology lattices,
compatibility of cup products and the elliptic calculation give
\[
 e_{V^\sigma}g_V^\vee r_V(v\otimes w)
 = e_{V^\sigma}r_{V^\sigma}(t_\ell v\otimes t_\ell w)
 = t_\ell^2 e_Vr_V(v\otimes w).
\]
Surjectivity gives the equality on the full completed dual. There is
no identification with this dual by the intersection form and no Tate twist.

Transfer this description to $T_S^*$ by choosing the K3 form to map
to the product form under $B_V^{-1}B_S$, and likewise on the target.
Under the same
rational identification $L^*$ is an overlattice of $T_S^*$. By the
hypothesis it is carried onto the corresponding completed overlattice
by this very map, which acts on the ambient rational completions by
$t^2$. Equality at every completion determines a lattice in $K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cube}]
The elliptic assertion was proved above. For a product apply
Lemma~\ref{level} with $L=T_S$. For a quotient, membership in $N$
is functorial and the condition \eqref{mod2} is preserved by
comparison with $\F_2$ coefficients and pullback along the conjugate
cover. At odd primes the completed sublattice is already the
full lattice. At 2 it is the inverse image of the indicated subspace
under reduction, so transport preserves it in both directions.
This proves the hypothesis of the lemma without discarding
the torsion trace. In particular $[T_S:L]$ is preserved. The determinant
of $T_S$ is invariant by Proposition~\ref{rank}, and in the quotient
$\det L=[T_S:L]^2\det(T_S)/4$.
Local scalar multiplication preserves multiplier orders. Taking the
product in \eqref{transport} gives $c_h^3 A$. Ordinary complex
conjugation conjugates the coefficient lattices and hence inverts
their classes.
\end{proof}

For maximal orders the exponent has another interpretation. The
Steinitz class of the direct sum of three rank-one projective modules
is the product of their ideal classes. Narbonne
\cite[Theorem 3.2 and proof of Proposition 4.1]{Narbonne} gives
the factor $c^r$ for the Steinitz class of a product of $r$ CM
elliptic curves. At $r=3$ this is exactly the factor above for the
auxiliary triple in the primitive maximal-order product case.
Lemma~\ref{level} explains why the same exponent still applies to
the coefficient lattice cut out by integral descent.
\section{Orbits of pairs and equality of discriminant sets}\label{orbits}

\begin{corollary}\label{equality}
For a product or quotient and $\sigma$ over $K$,
\[
 \DD(X^\sigma)=\DD(X)\quad\Longleftrightarrow\quad
 c_h^3 A\in\{A,A^{-1}\}.
\]
The same holds for the sets restricted to primitive charges.
If the sets differ, infinitely many indices $k\ell$ with $\ell$
prime distinguish them.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{normformula} and \ref{cube} with
Lemma~\ref{prime}. For a quotient use $X=Y$ and the halved form.
\end{proof}

In particular, when $A=1$, the index $k$ occurs on the conjugate
exactly when $c_h^3=1$. For general $A$ the condition for equality
is a union of the two conditions $c_h^3=1$ and $c_h^3=A^{-2}$.
It need not define a subgroup. This is why it is useful to compute
the orbit of the geometric pair first.

\subsection{Unmarked products}
Here $L=T_S$. Fix $K,m,f=f_S,g$ as in \eqref{gram} and
\eqref{data}. The isomorphism classes of pairs $(S,E)$ with these
data are parametrized by $(x,y)=([I],[J])\in G_f\times G_g$.
For $S$ this follows by removing the content $m$ and using the
oriented lattice classification \cite[Theorem 1.0.5]{Shimada}.
Indeed positive changes of basis act on $\tau_0$ by the full
$\mathrm{SL}_2(\Z)$, and its primitive polynomial with positive
leading coefficient recovers $[a,b,c]$. Conversely the ratio of an
oriented basis of any proper ideal gives such a polynomial by
\S\ref{norms}. With the basis $(1,\tau_0)$, the normalized norm form has
coefficients $[a,-b,c]$, so its proper class is inverse to the
polynomial label $[a,b,c]$. See \cite[Proposition 2.4]{Voight}
for our ideal convention and \cite[Remark 41]{Kani} for norm forms.
For $E$ it is the classification by homothety. No polarization,
involution or basis is marked. The Albanese description also recovers
the pair from the product.

Let $H_j$ be the ring class field of $\OO_j$. Use subscripts $h$ for
the extension maps to $G_h$ and put $R=\ker(G_f\to G_h)$.
Write $G[j]$ for elements killed by $j$ and $G^j$ for the image of
the $j$th power map in any abelian group $G$.

\begin{theorem}\label{pair}
The orbit of $(x,y)$ over $K$ consists of
\[
 (u^2x,vy),\qquad u\in G_f,\quad v\in G_g,\quad u_h=v_h .
\]
It has cardinality $|G_f||G_g|/(|G_h||R[2]|)$.
The field of moduli over $K$ is
$H_f^{G_f[2]}H_g$. A complete orbit invariant over $K$, taken up to inversion over $\Q$, is
\[
 x\,\widetilde y^{-2}\pmod{R^2}\quad\text{in }G_f/R^2,
 \qquad \widetilde y\in G_f,\quad \widetilde y_h=y_h .
\]
\end{theorem}
\begin{proof}
The class-group maps from finite id\`eles have kernels
$K^\times\widehat{\OO}_j^\times$. Their quotients are the ring
class groups by class field theory
\cite[Proposition 2.1 and Corollary 2.3]{Voight}.
In particular $H_f\cap H_g=H_h$. The product of the kernels
for $f,g$ is the kernel for $h$, since the two local orders
are nested at each prime. Consequently the simultaneous image is
the fiber product over $G_h$. Indeed two representatives agreeing
modulo the product of the kernels can be made equal by adjusting
each within its own kernel. Theorem~\ref{cube} gives the orbit.
The stabilizer in this fiber product is
$\{(u,1):u\in R[2]\}$, giving the cardinality.
On the absolute group over $K$, the stabilizer conditions are
$c_f^2=1$ and $c_g=1$, giving the stated fixed field. The first
factor recovers \cite[Theorem 5.4]{Laface}. We draw no conclusion
about descent to this field.

The proposed invariant is independent of the lift, since different
lifts differ by $R$. It is a homomorphism on the pair of class
groups, with kernel exactly the pairs $(u^2,v)$ with $u_h=v_h$.
Indeed $x\widetilde y^{-2}=r^2$ for $r\in R$ gives
$u=r\widetilde y$, $v=y$. This proves completeness. Complex
conjugation inverts both classes, giving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{first}]
Fundamentality gives $m=f=1$, and $g=1$ by assumption. Index one
occurs on the original product, so $A=1$. Theorem~\ref{pair}
gives $|G|$ pairs, one for each $c\in G$. Apply
Corollary~\ref{equality} and \eqref{n}.
\end{proof}

At fundamental discriminant, the pairs admitting $D$ are exactly
$(y^{-1},y)$. Permuting their elliptic labels sends such a pair to
$(c^{-1}y^{-1},cy)$. Geometric conjugation sends it to
$(c^2y^{-1},cy)$. These two operations coincide precisely when
$c^3=1$. Hence the locus splits into $|G|/|G[3]|$ intersections
with $K$-orbits, each containing $|G[3]|$ pairs.

\begin{corollary}\label{count}
Put $C=G_h^3$. Over the distinct isomorphism classes in a product or quotient orbit over $K$, the classes governing the indices are uniformly distributed in $AC$. The proportion admitting
index $kj$ is
\[
 \frac{\#\{B'\in AC:\text{some integral invertible ideal in }B'
                    \text{ has norm }j\}}{|C|}.
\]
The number of distinct discriminant sets is $|C|$ for $A\notin C$
and $(|C|+|C[2]|)/2$ for $A\in C$.
\end{corollary}
\begin{proof}
The map $\sigma\mapsto c_h^3$ is onto $C$. The class $A$
is intrinsic to the product pair. This holds on quotients too.
By Lemma~\ref{intrinsic} an isomorphism lifts, intertwining the deck
involutions and inducing an isomorphism on the Albanese bases.
Restrict the lift to a fiber over a fixed point of the base involution.
This recovers an isomorphism of the K3 surfaces with their involutions,
preserving the trace kernel, so both coefficient classes are preserved.
By Theorem~\ref{cube} the stabilizer of the geometry lies in the
kernel of $\sigma\mapsto c_h^3$. Thus the finite orbit maps to $AC$
with equal fiber sizes. Use \eqref{spec} for the proportion. By Lemma~\ref{prime}
only inversion identifies different classes. The coset and its
inverse meet precisely when $A^2\in C$, equivalently $A\in C$
since $G_h/C$ has exponent dividing three. In that case inversion
has $|C[2]|$ fixed points in $C$.
\end{proof}

The distribution for quotients does not require a classification of
Enriques involutions on the conjugate K3 surfaces.

\section{Three fundamental discriminants}\label{examples}
Set $\OO=\OO_K$, take $I=J=\OO$ and let $\pp$ be a prime over
$2$. Such products exist by \eqref{gram} with $m=1$ and the
principal form. Choose $\sigma$ with $c_1=[\pp]$. The governing
class on the conjugate is $[\pp^3]$. For a representative ideal
$U$, the values $N(z)/N(U)$ on $0\ne z\in U$ are norms of integral
ideals in the inverse class, hence also in $[U]$. We display the
calculation using $[a,b,c]$ for $ax^2+bxy+cy^2$.

\paragraph{Discriminant $-20$.}
Let $w=\sqrt{-5}$ and $\pp=(2,1+w)$. Here $\pp^2=(2)$,
and the two reduced forms are $[1,0,5]$ and $[2,2,3]$.
The second is the norm form of $\pp$ and has minimum 2.
Thus $S$ with $T_S=\operatorname{diag}(2,10)$ and
$E=\C/(\Z+w\Z)$ admits $-20$. Its conjugate has the same K3
isomorphism class and elliptic modulus $(1+w)/2$. Its least absolute
discriminant is $20\cdot2^2=80$. This is the exchange of elliptic
labels in \cite[(13.2)]{Moore}. On the conjugate the indices are
also written $(a^2+5b^2)/2$ with $a\equiv b\pmod2$.

An independent obstruction to exchanging the K3 partners comes
from the discriminant form. In $\operatorname{diag}(2,10)$ the
order-five generator $e_2/5$ has square $2/5$. In the second
lattice $\left(\begin{smallmatrix}4&2\\2&6\end{smallmatrix}\right)$
the generator $(1,-2)/5$ has square $4/5$. Their ratio is a
nonsquare modulo 5. In a unimodular even lattice a primitive
sublattice and its orthogonal complement have opposite discriminant
forms, by projecting the ambient lattice into the two duals.
Thus preservation of the geometric N\'eron--Severi lattice alone
precludes exchanging these two lattices. For a direct calculation
in the diagonal lattice write $\omega=(w,1)$. When
$\tau=(1+w)/2$, the column $p=(a,b)$ forces
$q=((a-5b)/2,(a+b)/2)$ by taking real parts. This gives exactly
the parity condition and the index above.

\paragraph{Discriminants $-23$ and $-47$.}
Put $w=(1+\sqrt D)/2$ and $\pp=(2,w)$. The reduced forms are,
respectively,
\[
 [1,1,6],\ [2,\pm1,3]
 \qquad\text{and}\qquad
 [1,1,12],\ [2,\pm1,6],\ [3,\pm1,4].
\]
These lists follow by $|b|\le a\le c$, $3a^2\le |D|$ and the
positive boundary convention. The nonprincipal class $[\pp]$ has
order 3 or 5, respectively. In both cases $\pp^3=(8,w-r)$,
with $r=2$ or $4$ respectively. These are the even roots modulo
8 of $x^2-x+(1-D)/4$. Indeed the quotient has order 8 and its
only prime lies over $\pp$. The corresponding norm forms are
$[8,-3,1]$ and $[8,-7,3]$, reducing up to inversion to
$[1,1,6]$ and $[3,1,4]$. Thus the minima are $23$ and
$47\cdot3^2=423$. Changing only the last elliptic curve uses
$[\pp]$ in each case, giving $92$ and $188$.

\subsection{A relative orientation check}
Write $\eta=e+\tau e'$ with $\Im\tau>0$. From
$p=\Re(z\omega)$ and $q=\Re(z\tau\omega)$ one obtains
\[
 q-\bar\tau p=\tfrac12(\tau-\bar\tau)z\omega .
\]
This is the line in \cite[(4.4a), (4.6)]{Moore} and
\cite[Theorem 2.15]{Fan}. When $p,q$ form an integral basis of
$T_S$, their coefficient ideal for the K3 line is therefore
$\Z+\Z\bar\tau$, in the inverse class to $J=\Z+\Z\tau$.

There is a sign issue if one reads the Kummer partner in
\cite[(4.28)--(4.29)]{Moore} literally as a holomorphic
Shioda--Inose construction. His matrix (3.4) uses $(p,-q)$, whereas
$q-\bar\tau p$ has positive orientation in $(p,q)$ in our convention.
Using $(p,q)$ in his (4.20) changes the second elliptic modulus
by the integer $p\cdot q$. At fundamental discriminant the displayed
first elliptic modulus is $\tau$ and the second generates the principal
order. Their product has coefficient class $[J]$ by
\eqref{restriction}. To realize the line just computed one needs
$-\bar\tau$ for the first modulus, leaving the outer elliptic
modulus $\tau$ unchanged. For instance, $p^2=4$, $q^2=6$ and
$p\cdot q=1$ give $\tau=(1+\sqrt{-23})/4$. Now $[J]$ has
order three. Repeating $[J]$ would give $A=[J]^2$ and minimum
$92$ instead of $23$. This issue is invisible at $-20$, where
inversion fixes both classes. The failure of simultaneous
preservation at $-20$ is independent of this choice.
\section{Explicit free quotients}\label{lieberman}
We now calculate on Kummer surfaces. This gives both the example of
Theorem~\ref{introY} and a way to see how the translation points
affect the minimum.

\subsection{The translation points}
Let $V=F_1\times F_2$ with $F_i=\C/\Lambda_i$, and let
$S=\Km(V)$. The half-shifts already appear in
\cite[\S2, after (2.2)]{FHSV}. For nonzero two-torsion points
$a=\alpha/2\bmod\Lambda_1$, $b=\delta/2\bmod\Lambda_2$, the map
\[
 (x,y)\longmapsto(x+a,-y+b)
\]
commutes with inversion and gives a Lieberman involution $\iota$ on
$S$. Indeed a fixed point modulo either sign would force one of
$a,b$ to vanish, and the exceptional curves are permuted in pairs.
Write $s:\widetilde V\to V$ for the blowup at $V[2]$ and
$d:\widetilde V\to S$ for the degree-two morphism. The homomorphism
$\beta=d_*s^*$ identifies $T_V(2)$ with $T_S$, where $(2)$ doubles
the form \cite[Proposition 4.4.1]{Shimada}.

\begin{lemma}\label{evaluate}
For $v\in H^1(F_1)\otimes H^1(F_2)$ one has
\[
 \beta v\in M\quad\Longleftrightarrow\quad
 v(\alpha,\delta)\equiv0\pmod2.
\]
In particular the same test applies to $T_V$.
\end{lemma}
\begin{proof}
The involution negates the mixed summand, so $r_*\beta v$ belongs
to $H^2(B,\Z)_{\rm tors}=\{0,K_B\}$, writing $K_B$ also for its
Chern class. Choose $w\in H^2(B,\F_2)$ outside the image of integral
cohomology. It pairs to one with $K_B\bmod 2$
\cite[\S3.2]{Beauville}. Thus the test is the vanishing of
\[
 (w,r_*\beta v)=(s_*d^*r^*w,v)\quad\text{in }\F_2 .
\]
Only the mixed component contributes. Huryn and Newman
\cite[\S2.4 and Proposition 2.5, including its proof]{HN} compute
precisely this component. Indeed $w$ maps to the nonzero Brauer
class since all integral classes on $B$ are algebraic. In their
notation the component is $\alpha_{a^\vee}\otimes\alpha_b$.
Under the identification $F_i[2]=\Lambda_i/2\Lambda_i$ and
Poincar\'e duality, pairing with it evaluates the two arguments
at $\alpha$ and $\delta$ modulo 2. This gives the assertion.
\end{proof}

For context, \cite[Proposition 3.4]{Beauville} describes the
pullback of the Brauer generator on $T_S$. See also
\cite[Corollary B(i)]{SV} for the nonisogenous product case,
\cite[Theorem 20 and \S7.10]{GS} for vanishing examples and
\cite[Proposition 3.3, Theorem 3.8 and Lemma 3.10]{Jaklitsch}
for a calculation for nonisogenous curves. The isogeny criterion for
vanishing in the Lieberman family is \cite[Corollary 2.8]{HN}.

Here is a Betti version of the local-system argument in
\cite[proof of Proposition 2.5]{HN}. Mark the two elliptic curves and fix the two nonzero
residues in their homology. Over the connected product of upper
half-planes one can blow up the sixteen disjoint sections and take
both successive quotients in families. The mixed trace
$r_*\beta$ into the canonical order-two subgroup is a map of local
systems, hence constant in the marking. It is invariant under the
separate basis changes fixing the two residues. Modulo 2 each
stabilizer fixes exactly the line of its chosen nonzero vector,
since $\mathrm{SL}_2(\Z)$ surjects modulo 2. The sole possible
nonzero functional is therefore evaluation at their tensor.
On a very general nonisogenous pair the mixed summand equals $T_V$ by the
absence of homomorphisms between the factors. There the Brauer
pullback is nonzero by \cite[Corollary B(i)]{SV}, so the functional is
nonzero by \cite[Proposition 3.4]{Beauville}. This also proves the
test on the isogenous fibers by constancy.

\subsection{The exact local condition for maximal orders}
Suppose all three elliptic curves $F_1,F_2,E$ have the same maximal
CM order $\OO=\OO_K$. Use period lattices in $K$ and put
\[
 I_0=\Lambda_1\Lambda_2,\quad J=P(H^1(E),\eta),\quad
 \mathfrak d=2\OO+\alpha\delta I_0^{-1},\quad
 \mathfrak m=2\OO\,\mathfrak d^{-1}.
\]
Thus $\mathfrak m$ is an integral ideal dividing $(2)$. Here $I_0$
refers to the full Kummer transcendental lattice before imposing
the trace condition. Use $N$ also for absolute ideal norm in $\OO$.

\begin{proposition}\label{local}
For the associated free threefold quotient,
\begin{equation}\label{localformula}
 \DD(Y)=\{D_K\,N(\mathfrak m)^2 N(\bb')^2:
  0\ne\bb'\subseteq\OO,\quad
  [\bb']=[I_0J][\mathfrak m]^{-1}\}.
\end{equation}
The ideal $\mathfrak m$ is unchanged by simultaneous conjugation
over $K$, whereas $[I_0J]$ is multiplied by $c_1^3$.
\end{proposition}
\begin{proof}
The lattice $T_V$ has determinant $|D_K|$ by
\cite[Corollary 6.4.3]{Shimada}, and its coefficient ideal is $I_0$
by \eqref{restriction}. For a charge integral on the cover write
$\bb=z\sqrt{D_K}\,I_0J$ as in Theorem~\ref{normformula}.
One may identify $T_V$ with $\Hom(I_0,\Z)$ by dualizing
\eqref{restriction}. Its elements restrict on mixed homology
to functionals of the product of the two arguments. Accordingly,
by Lemma~\ref{evaluate} the two extra parity conditions say
\[
 \Tr(z\alpha\delta J)\subseteq2\Z
 \quad\Longleftrightarrow\quad
 \bb\,\alpha\delta I_0^{-1}\subseteq 2\OO
 \quad\Longleftrightarrow\quad \bb\subseteq\mathfrak m .
\]
The first equivalence uses the trace dual of $\OO$ and the
$\OO$-module property of $J$. The last uses integrality of $\bb$.
Writing $\bb=\mathfrak m\bb'$ gives exactly the displayed classes.
The determinant of $T_S$ is $4|D_K|$, so the factor of four
cancels in \eqref{deltaY}. Here the index upstairs is $N(\bb)$.

The ideal $\mathfrak d$ is independent of the lifts since changing
either by twice a period changes its product by an element of $2I_0$.
In the CM uniformizations of \S\ref{cm}, the two lifts at 2 change
modulo twice their new lattices by multiplication by $t_2$ each,
while the product lattice changes by $t_2^2$. Hence $\mathfrak d$
is unchanged at 2 and is the unit ideal elsewhere. This proves both
transformation statements.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{introY}]
Set $K=\Q(\sqrt{-5})$, $w=\sqrt{-5}$, and
$F_1=F_2=E=\C/\OO$. Take $\alpha=\delta=1+w$, giving nonzero
shifts. Since $(1+w)^2=-4+2w\in2\OO$ one has $\mathfrak m=\OO$.
Choose $\sigma$ inducing the nonprincipal ideal class over 2.
The original and conjugate classes in \eqref{localformula} are
$1$ and $[(2,1+w)]^3=[(2,1+w)]$. Section~\ref{examples} gives
minimum norms 1 and 2. The result follows from \eqref{localformula},
Proposition~\ref{rank} and Lemma~\ref{intrinsic}.
\end{proof}

\paragraph{Explicit witnesses.}
For a direct check, the original ordered bases $(1,w)$ on both
coefficient lattices give the matrix
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
by extracting the coefficient of $w$ in the product.
On the conjugate take all three elliptic lattices equal to
$\pp=(2,1+w)$. Thus $I_0=\pp^2=(2)$ and $J=\pp$. Use bases
$(2,2w)$ and $(2,1+w)$. An integral functional taking the values
$x,y$ on the basis $(4,2+2w)$ of $\pp^3$ gives
\[
 C=\begin{pmatrix}x&y\\2y-x&y-3x\end{pmatrix},
 \qquad -\det C=3x^2-2xy+2y^2=2x^2+(x-y)^2+y^2 .
\]
The minimum is 2, attained at $(0,1)$. Both minimizing matrices are
primitive. One can also check the absence of a descent obstruction
using \cite[Corollary 2.8]{HN}. Multiplication by $1+w$ modulo 2
has kernel and image the line of the chosen shift. This property
persists under conjugation.

\paragraph{Other choices of shifts.}
The residue classes of the two lifts can be counted locally after
trivializing the two ideals at 2. If 2 splits, the three nonzero
elements of $\OO/2\OO=\F_2\times\F_2$ are the unit and the two
idempotents with one nonzero coordinate. If it ramifies, the ring
is $\F_2[\epsilon]/(\epsilon^2)$ with two units and one nonzero
nilpotent. If it is inert, the ring is a field. Counting the nine
ordered pairs gives the following multiplicities, before automorphisms.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Factorization & Values of $\mathfrak m$ (multiplicity) \\
\midrule
$(2)=\pp\bar\pp$, split & $\OO\ (2),\ \pp\ (3),\ \bar\pp\ (3),\ (2)\ (1)$\\
$(2)=\pp^2$, ramified & $\OO\ (1),\ \pp\ (4),\ (2)\ (4)$\\
$(2)$ prime & $(2)\ (9)$\\
\bottomrule
\end{tabular}
\end{center}
In particular the split cases $-23$ and $-47$ also realize the
product minima on free quotients by choosing complementary
idempotents. At $-20$ the four choices with $\mathfrak m=\pp$
reverse the direction of change. They give $320$ on the original
quotient and $80$ on the conjugate, by \eqref{localformula}.
The translation data can therefore change the answer even with the
three elliptic curves fixed.

For split or ramified 2 this list even exhausts the possible
discriminant sets as the Enriques involution on this fixed Kummer
surface varies. In fact $r_*|_{T_S}$ takes values in $\Z/2$ for any
such involution and hence corresponds to an element of $I_0/2I_0$
by \eqref{restriction}. Locally trivialize $\Lambda_i$ over $\OO$
at 2. Every nonzero residue of $I_0$ is a product of two nonzero
residues by taking the first one to be a generator. Zero is also a
product of two nonzero residues in either nonfield case. Thus every
possible functional occurs among the shifts by Lemma~\ref{evaluate}.
The multiplicities in the table count shifts only. Compare
\cite[Theorem A]{SV} for the realization of nonzero Brauer classes.

\subsection{A test at 2 with unequal elliptic conductors}\label{leveltest}
Take $K=\Q(\sqrt{-11})$, $w=(1+\sqrt{-11})/2$,
$\Lambda_1=\Lambda_2=\OO_K$, $\alpha=\delta=1$ and
$J=\OO_2$. Now 2 is inert. By Lemma~\ref{evaluate}, the dual
of the column kernel enlarges $I_0$ to
$I=I_0+\tfrac12\Z$, so
$I=\tfrac12\OO_2$. The halved column lattice has determinant $44$.
The proper classes at discriminant $-44$ have reduced forms
$[1,0,11]$ and $[3,\pm2,4]$.

Choose $t_2=w$ and all other components one. The two auxiliary
elliptic lattices stay fixed, while the two shifts change to $w/2$
and hence the product of their lifts to $w^2=w-3$. The new
coefficient lattices have bases
\[
 I'=\langle1,(w-1)/2\rangle,\qquad J'=\langle2,w\rangle.
\]
Indeed the latter is the inverse image of the line of $w$ modulo
$2\OO_K$. For both $(I,J)$ and $(I',J')$ the product basis is
$(1/2,w)$. A functional with values $a,b$ on this basis gives
respectively, using $(1/2,w)$ and $(1,2w)$ initially,
\[
 \begin{pmatrix}a&b\\b&2b-12a\end{pmatrix},\qquad
 \begin{pmatrix}4a&b\\b-2a&-3a\end{pmatrix}.
\]
Both negative determinants are $(b-a)^2+11a^2$, giving minimum
absolute discriminant $44$. Keeping $I$ fixed and replacing only
$J$ gives, in the product basis $(1,w/2)$, the negative determinant
$3a^2-2ab+4b^2$ with minimum 3, hence $396$. Thus transport of the
level in Lemma~\ref{level} matters even when $S^\sigma\simeq S$.
\section{All possible column lattices on a fixed K3 surface}\label{classify}
The shift calculation raises a converse question. As the Enriques
involution varies on a fixed singular K3 surface, which restrictions
can it impose? We answer this for the actual subgroups of $T=T_S$,
with the convention that their forms are halved on the quotient.
Define
\[
 q_T:T/2T\longrightarrow\F_2,\qquad q_T(v)=v^2/2\bmod2 .
\]
Write $M_\iota$ for the trace kernel in \S\ref{descent} and
$L_\iota=T\cap M_\iota$. We use the classification of the small
discriminants in \cite[\S3.2]{ShV} and the embedding criterion of
\cite[Theorems 2.4--2.5 and Corollary 2.6]{SV}.

For clarity, the existence condition in the next theorem is known.
By Sert\"oz \cite[Theorem 1]{Sert}, in the formulation of
\cite[Theorem 3.2.1]{ShV}, a singular K3 surface admits an Enriques
involution exactly when $\det T\not\equiv3\pmod8$ and $T$ is none
of $\operatorname{diag}(2,2)$, $\operatorname{diag}(2,4)$,
$\operatorname{diag}(2,8)$.

\newpage
\begin{theorem}\label{classification}
Let $S$ be a singular K3 surface admitting an Enriques involution.
The following list exhausts the possibilities.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\det T$ is odd, there is a unique nonzero residue $v$ with
$q_T(v)=1$. Every $L_\iota$ is the preimage of the line spanned by $v$.
\item If $\det T$ is even and $q_T$ is nonzero, then $L_\iota=T$
for every such involution.
\item If $q_T=0$, then $S$ is Kummer. All three index-two
sublattices of $T$ occur. The full lattice also occurs, with precisely
one exception up to isomorphism of lattices,
\[
 T\simeq\begin{pmatrix}4&2\\2&4\end{pmatrix}.
\]
\end{enumerate}
\end{theorem}

In particular, in the Kummer case the nonzero characters are already
realized by \cite[Theorem A]{SV}. The question left for the list
is when the zero character occurs. By \cite[Theorem 2.4]{SV} this
means that the Brauer generator on the Enriques surface pulls back
to zero. The general embedding problem is studied by
Brandhorst, Sonel and Veniani \cite[Proposition 3.10 and Example 3.17]{BSV},
including the rank-ten idoneal genera. Here we prescribe the
character and give a direct construction avoiding enumeration of
these genera.

\begin{proof}
For a given involution project $T\subset N=W(2)\oplus U$ to the
last summand modulo 2. In the basis $s,t$ the projection
$\lambda:T/2T\to\F_2^2$ satisfies
\[
 q_T(v\bmod2)=xy,\qquad v\in L_\iota\ \Longleftrightarrow\ x=y,
 \qquad (x,y)=\lambda(v\bmod2).
\]
Here $W$ is even, and the membership statement is for an integral
lift. If $\det T$ is odd, the polar form of $q_T$ is nondegenerate,
so $\lambda$ is an isomorphism. The unique residue with value one
maps to $(1,1)$. If $\det T$ is even, the off-diagonal entry of the
even rank-two lattice is even. Then $q_T$ is linear. If nonzero,
its two vectors of value one span $T/2T$, and both lift into $M_\iota$.
This is also \cite[Corollary 2.8]{SV}, since a basis modulo 2 lifts
to an integral basis.

Suppose $q_T=0$. Then $T=T_0(2)$ with $T_0$ even. By
\cite{SM,SI} and \cite[Propositions 4.4.1 and 6.4.1]{Shimada},
take a product of two CM elliptic curves with oriented transcendental
lattice $T_0$. Its Kummer surface has oriented lattice $T$ and
hence is isomorphic to $S$. Conversely the transcendental lattice of
a Kummer surface has this divisibility, as recalled in \cite[\S3]{SV}.
By \cite[Theorems A and 2.4]{SV} every nonzero character of $T/2T$
occurs. For the zero character, \cite[Corollary 2.6(ii)]{SV} asks
for a primitive embedding into $N$ with image in the abstract
sublattice $M$ of Proposition~\ref{descentprop}, whose orthogonal
complement in $N$ contains no vector of square $-2$.

\smallskip
\noindent\emph{Construction.}
Choose a reduced Gram matrix
$\left(\begin{smallmatrix}2a&b\\ b&2c\end{smallmatrix}\right)$
for $T_0$, so $|b|\le a\le c$. Assume $c\ge2$.
In the halved pairing on $M$ use a hyperbolic basis $e,f$ in $W$
and write $P=s+t$, $Q=s-t$, with squares $1,-1$. Set
\[
 x=\lfloor\sqrt{4c+1}\rfloor,\qquad
 y=\begin{cases}1& x\text{ odd},\\2&x\text{ even},\end{cases}
 \qquad m_0=x^2-y^2-2c .
\]
The integer $m_0$ is even and positive. Indeed
$4c+2\le(x+1)^2$ gives
$m_0\ge(x-1)^2/2-y^2>0$, as $x\ge3$ and even $x$ is at least 4.
Choose $z\in E_8(-1)$ of square $-m_0$ with $z\notin2E_8(-1)$.
In the coordinate model take
\[
 z=(1,1,r_1,r_2,r_3,r_4,0,0),\qquad
 \sum r_i^2=m_0-2 .
\]
The four-square theorem gives the $r_i$. The coordinate sum is
even, so $z\in D_8\subset E_8$, and every double in $E_8$ has
coordinates all of the same parity.

The required embedding sends the basis to
\begin{equation}\label{embed}
 e+af,\qquad bf+z+xP+yQ .
\end{equation}
With the halved pairing the Gram matrix is that of $T_0$.
For primitivity in $N$ use the unit $e$-coordinate of the first
vector. The last two coordinates of the second in $s,t$ are
$x+y,x-y$ whose gcd divides $2y$, a power of two. Since
$z\notin 2E_8(-1)$ the second vector is primitive modulo the first.

\smallskip
\noindent\emph{Excluding roots.}
A vector of square $-2$ in $N$ belongs to $M$, since its final
two coordinates must both be odd. If orthogonal to the first vector
of \eqref{embed}, it has the form $A(e-af)+v+uP+jQ$ with
$v\in E_8(-1)$. Its square in the halved form is $-1$. Writing
$\|v\|^2=-v^2$, orthogonality to the second vector then gives
\[
 2aA^2+\|v\|^2+j^2=u^2+1,\qquad xu=-Ab-(v,z)+jy.
\]
Cauchy--Schwarz yields
\[
 x^2u^2\le \big(b^2/(2a)+m_0+y^2\big)(u^2+1),
 \qquad
 (2c-b^2/(2a))(u^2+1)\le x^2 .
\]
The coefficient on the left is at least $3c/2$ and $x^2\le4c+1$,
so $|u|\le1$. For $u=0$ we get $A=v=0$ and $j=\pm1$, impossible
as $y\ne0$. For $|u|=1$, parity makes $j$ even and $j^2\le2$ gives $j=0$. If $A\ne0$ we get
$a=1$, $|A|=1$ and $v=0$, forcing $x=|b|\le1$. Otherwise
$\|v\|^2=2$ and $x^2\le2m_0$, contrary to $x^2<4c+2y^2$.
This proves existence for every $c\ge2$.

\par\penalty-300\smallskip
\noindent\emph{The two small lattices.}
For $c=1$ we have $a=1$. When $b=0$ use
$\Km((\C/\Z[i])^2)$ with both lifts $1+i$. The square lattice
admits a reflection, so this model realizes either orientation.
Their product belongs to $2\Z[i]$, so Lemma~\ref{evaluate} gives
the zero character. A vanishing example on this surface already
appears in \cite[\S7.10]{GS}. When $|b|=1$ the lattice $T$ is the exception
in the statement. By Shimada--Veniani \cite[Tables 3.1--3.2, row $d=12$, {$[4,2,4]$}]{ShV}, for each of the three conjugacy classes of
Enriques involutions the algebraic anti-invariant lattice is the
negative of $N_{10,3}^{246}(2)=(A_2\oplus E_8)(2)$ in their notation. In particular
all its squares are divisible by four.
By Beauville's criterion \cite[Corollary 5.7]{Beauville}, vanishing
of the Brauer pullback requires an anti-invariant algebraic class
of square $2$ modulo 4. Hence the zero character cannot occur.
This completes the proof.
\end{proof}

\subsection{An example beyond the nine shifts}
\begin{corollary}\label{inert}
Take $D_K=-115$, $F=\C/\OO_K$, $S=\Km(F\times F)$ and $E=F$.
There is an Enriques involution yielding minimum $115$, changing to
$2875$ under conjugation by the class of the prime above 5. All nine
Lieberman shifts on this presentation give $1840$ changing to $46000$.
\end{corollary}
\begin{proof}
The principal form is $[1,1,29]$. Theorem~\ref{classification}
gives an involution with full column group, so the halved lattice
has determinant $115$. We can take $S$ with its involution over $\Qbar$. In fact
Hulek and Sch\"utt \cite[Corollary 2.3 and Theorem 2.4]{HS}
give a model with all involutions defined over the ring class
field for the full discriminant $-\det T_S$. The field of moduli of the unmarked pair
was computed separately in \S\ref{orbits}.
The same full-column condition holds on conjugating by
Theorem~\ref{cube}. The sole other reduced form is $[5,5,7]$.
The prime above 5 thus represents a class of order two, whose cube
has minimum norm 5. Formula~\eqref{spec} yields $115$ and
$115\cdot5^2=2875$. Since 2 is inert, for the nine shifts
$\mathfrak m=(2)$ has norm four and is principal, multiplying both
minima by sixteen in \eqref{localformula}.
\end{proof}
\clearpage
\section{Scope and verification}\label{scope}
For the two families studied here the extreme plane remains
rational under conjugation, while the least absolute discriminant
of an integral charge can change. At $-20$ the obstruction already occurs for a primitive
charge spanning the full product column lattice and defining a
primitive binary form. On the free quotient the same change occurs
for shifts with trivial trace character. The calculation at $-11$
shows why in general one must keep track of the trace character
even when the K3 surface stays fixed.

The distinction between geometric conjugation and permutation
of elliptic labels is essential. The latter can prescribe a different
K3 partner. Neither the existence of a state for each integral class
nor a duality relating states follows from the cohomological
calculation. In particular we leave open the question about the
supergravity duality group in \cite[Question 2.6]{BKOR}.

\paragraph{Reproducible calculations.}
The accompanying \texttt{anc/charge\_check.py} computes in the basis
$1,w$ of the maximal order, with
$w^2=t w-(t-D_K)/4$ and $t\in\{0,1\}$ congruent to $D_K$ modulo 2.
It takes a Hermite basis of the four period products and forms the
determinant of the matrix of a general integral functional on that
basis. Gauss reduction gives the minimum exactly. This calculation
uses neither an index cutoff nor the cubic rule to find the minimum
on a specified pair of lattices. It compares the reduced forms with
the norm formula and tests a signed determinant identity on 90,642
ordered pairs. These range over all reduced primitive forms for the
14 field discriminants listed in the code and both conductors from
1 through 8.
For 126 pairs of shifts it compares direct parity conditions with the
enlarged coefficient lattice $I_0+\Z\,\alpha\delta/2$, the linear
dual of the kernel in Lemma~\ref{evaluate}. For these principal inputs
twice the original index-one charge always descends. Thus the
independent search need only test $x^2+txy+(t-D_K)y^2/4\le4$.
Completing the square bounds both coordinates in absolute value
by 4. A separate test forms the product lattices for the three
pairs of lattices in \S\ref{leveltest} and recovers $44,44,396$.

The second program, \texttt{anc/embedding\_check.py}, checks the
construction \eqref{embed} for $2\le c\le10{,}000$. For each $c$
it constructs $z$, tests primitivity and the bound for $|u|\ge2$,
and enumerates the 240 roots of $E_8$ to test the remaining
inner products. It also checks both reduced forms at $-115$ and
computes the minima for all nine shifts on each of the two products.
These are finite arithmetic checks. The proofs of geometric
conjugation and of integral descent are independent of them.

Both programs use only the Python standard library. They can be
run from the extracted source directory with assertions enabled.
\begin{quote}\ttfamily
python3 -B anc/charge\_check.py\\
python3 -B anc/embedding\_check.py
\end{quote}

\paragraph{Research and writing.}
Christopher D. Long directed this research. OpenAI Codex
developed arguments, searched the literature, wrote and ran the
verification programs, prepared most of the text and assisted with
independent reviews and revision. No part of this contribution has
been checked and understood by a human.
\clearpage\begingroup\small
\renewcommand{\refname}{References}
\newcommand{\locators}{Where a journal article and an arXiv version are both listed, numbered references follow the arXiv version.}
\let\stdrefs\thebibliography
\renewcommand{\thebibliography}[1]{\stdrefs{#1}\item[]\hspace*{-\leftmargin}\emph{\locators}}

\endgroup

\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{.40em}

\bibitem{Allcock} D. Allcock, \href{https://arxiv.org/abs/math/9905166v1}{The period lattice for Enriques surfaces}, \href{https://doi.org/10.1007/pl00004410}{Math. Ann. \textbf{317} (2000), 483--488}. arXiv:math/9905166v1 (1999).
\bibitem{ADJM} E. Andriyash, F. Denef, D. L. Jafferis and G. W. Moore, \href{https://arxiv.org/abs/1008.3555v1}{Bound state transformation walls}, \href{https://doi.org/10.1007/jhep03(2012)007}{JHEP \textbf{03} (2012), 007}. arXiv:1008.3555v1 (2010).
\bibitem{Aspinwall} P. S. Aspinwall, \href{https://arxiv.org/abs/hep-th/9510142v2}{An $N=2$ dual pair and a phase transition}, \href{https://doi.org/10.1016/0550-3213(95)00611-7}{Nuclear Phys. B \textbf{460} (1996), 57--76}. arXiv:hep-th/9510142v2 (1995).
\bibitem{Banerjee} N. Banerjee, A. Bhand, S. Dutta, A. Sen and R. K. Singh, \href{https://arxiv.org/abs/2006.02494v2}{Bhargava's cube and black hole charges}, \href{https://doi.org/10.1007/s40687-020-00237-0}{Res. Math. Sci. \textbf{8} (2021), article 3}. arXiv:2006.02494v2 (2020).
\bibitem{BS} S. Banerjee and A. Sen, \href{https://arxiv.org/abs/0801.0149v1}{S-duality action on discrete T-duality invariants}, \href{https://doi.org/10.1088/1126-6708/2008/04/012}{\emph{J. High Energy Phys.} \textbf{04} (2008), article 012}.
\bibitem{Beauville} A. Beauville, \href{https://arxiv.org/abs/0902.3721v3}{On the Brauer group of Enriques surfaces}, \href{https://doi.org/10.4310/mrl.2009.v16.n6.a1}{\emph{Math. Res. Lett.} \textbf{16} (2009), 927--934}.
\bibitem{BKOR} N. Benjamin, S. Kachru, K. Ono and L. Rolen, \href{https://arxiv.org/abs/1807.00797v3}{Black holes and class groups}, \href{https://doi.org/10.1007/s40687-018-0164-y}{\emph{Res. Math. Sci.} \textbf{5} (2018), article 43}.
\bibitem{Bhargava} M. Bhargava,
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v159-n1-p03.pdf}{Higher composition laws I: A new view on Gauss composition, and quadratic generalizations},
\href{https://doi.org/10.4007/annals.2004.159.217}{\emph{Ann. of Math.} \textbf{159} (2004), 217--250}.
\bibitem{BDM} L. Borsten, M. J. Duff and A. Marrani,
\href{https://arxiv.org/abs/2006.03574v2}{Black holes and higher composition laws},
arXiv:2006.03574v2 (2020).
\bibitem{BSV} S. Brandhorst, S. Sonel and D. C. Veniani, \href{https://arxiv.org/abs/2003.08914v7}{Idoneal genera and K3 surfaces covering an Enriques surface}, \href{https://doi.org/10.1016/j.jpaa.2025.107974}{\emph{J. Pure Appl. Algebra} \textbf{229} (2025), article 107974}.
\bibitem{Brunner} I. Brunner, J. Distler and R. Mahajan, \href{https://arxiv.org/abs/hep-th/0106262v1}{Return of the torsion D-branes}, \href{https://doi.org/10.4310/atmp.2001.v5.n2.a4}{\emph{Adv. Theor. Math. Phys.} \textbf{5} (2001), 311--352}.
\bibitem{DDMP} A. Dabholkar, F. Denef, G. W. Moore and B. Pioline, \href{https://arxiv.org/abs/hep-th/0502157v4}{Exact and asymptotic degeneracies of small black holes}, \href{https://doi.org/10.1088/1126-6708/2005/08/021}{JHEP \textbf{08} (2005), 021}. arXiv:hep-th/0502157v4 (2005).
\bibitem{Fan} Y.-W. Fan and A. Kanazawa, \href{https://arxiv.org/abs/2108.07262v1}{Attractor mechanisms of moduli spaces of Calabi--Yau 3-folds}, \href{https://doi.org/10.1016/j.geomphys.2022.104724}{J. Geom. Phys. \textbf{185} (2023), article 104724}. arXiv:2108.07262v1 (2021).
\bibitem{FLY} H. Fang, Z. Lu and K.-I. Yoshikawa,
\href{https://lu.math.uci.edu/pdfs/publications/2006-2010/27.pdf}{Analytic torsion for Calabi--Yau threefolds},
\href{https://doi.org/10.4310/jdg/1221066631}{\emph{J. Differential Geom.} \textbf{80} (2008), 175--259}.
\bibitem{FHSV} S. Ferrara, J. A. Harvey, A. Strominger and C. Vafa, \href{https://arxiv.org/abs/hep-th/9505162v2}{Second-quantized mirror symmetry}, \href{https://doi.org/10.1016/0370-2693(95)01074-z}{\emph{Phys. Lett. B} \textbf{361} (1995), 59--65}.
\bibitem{FK} \'E. Fouvry and P. Koymans,
\href{https://doi.org/10.1016/j.indag.2025.01.005}{Binary quadratic forms with the same value set},
\emph{Indag. Math.} \textbf{36} (2025), 1157--1179.
\bibitem{GS} A. Garbagnati and M. Sch\"utt, \href{https://arxiv.org/abs/1006.4952v3}{Enriques surfaces: Brauer groups and Kummer structures}, \href{https://doi.org/10.1307/mmj/1339011529}{\emph{Michigan Math. J.} \textbf{61} (2012), 297--330}.
\bibitem{GKT} M. G\"unaydin, S. Kachru and A. Tripathy, \href{https://arxiv.org/abs/1903.02323v3}{Black holes and Bhargava's invariant theory}, \href{https://doi.org/10.1088/1751-8121/abb2b8}{J. Phys. A \textbf{53} (2020), 444001}. arXiv:1903.02323v3 (2020).
\bibitem{HM} J. A. Harvey and G. Moore, \href{https://arxiv.org/abs/hep-th/9611176v1}{Exact gravitational threshold correction in the Ferrara--Harvey--Strominger--Vafa model}, \href{https://doi.org/10.1103/physrevd.57.2329}{Phys. Rev. D \textbf{57} (1998), 2329--2336}. arXiv:hep-th/9611176v1 (1996).
\bibitem{HK} K. Hashimoto and A. Kanazawa, \href{https://arxiv.org/abs/1511.08778v4}{Calabi--Yau threefolds of type K (II): Mirror symmetry}, \href{https://doi.org/10.4310/cntp.2016.v10.n2.a1}{\emph{Commun. Number Theory Phys.} \textbf{10} (2016), 157--192}.
\bibitem{HS} K. Hulek and M. Sch\"utt, \href{https://arxiv.org/abs/1002.1598v2}{Arithmetic of singular Enriques surfaces}, \href{https://doi.org/10.2140/ant.2012.6.195}{Algebra Number Theory \textbf{6} (2012), 195--230}. arXiv:1002.1598v2 (2010).
\bibitem{HN} J. Huryn and W. C. Newman,
\href{https://arxiv.org/abs/2609.04360v1}{On the torsion in the Chow motive of an Enriques surface},
arXiv:2609.04360v1 (2026).
\bibitem{Jaklitsch} T. Jaklitsch,
\href{https://arxiv.org/abs/2610.19307v1}{Zero-cycles and Brauer groups on certain Enriques surfaces},
arXiv:2610.19307v1 (2026).
\bibitem{Kani} E. Kani,
\href{https://www.queensu.ca/academia/kani/sites/acadkaniwww/files/uploaded_files/Papers/CMprod3.pdf}{Products of CM elliptic curves},
\href{https://doi.org/10.1007/s13348-010-0029-1}{\emph{Collect. Math.} \textbf{62} (2011), 297--339}.
\bibitem{Laface} R. Laface, \href{https://arxiv.org/abs/1601.05579v2}{The field of moduli of singular K3 surfaces}, \href{https://doi.org/10.1007/s10231-019-00889-y}{\emph{Ann. Mat. Pura Appl.} \textbf{199} (2020), 509--531}.
\bibitem{Notes} C. D. Long,
\emph{Moore's attractor conjectures}, unpublished working notes
(2026), revision \texttt{9466f05}.
\bibitem{Etale} J. S. Milne,
\href{https://www.jmilne.org/math/CourseNotes/LEC.pdf}{Lectures on \'etale cohomology},
version 2.21 (2013).
\bibitem{Milne} J. S. Milne,
\href{https://www.jmilne.org/math/CourseNotes/CM.pdf}{Complex multiplication},
version 0.10 (2020).
\bibitem{Short} G. Moore,
\href{https://arxiv.org/abs/hep-th/9807056v2}{Attractors and arithmetic},
arXiv:hep-th/9807056v2 (1998, revised 2003).
\bibitem{Moore} G. Moore,
\href{https://arxiv.org/abs/hep-th/9807087v3}{Arithmetic and attractors},
arXiv:hep-th/9807087v3 (1998, revised 2007).
\bibitem{Lectures} G. W. Moore,
\href{https://arxiv.org/abs/hep-th/0401049v4}{Les Houches lectures on strings and arithmetic},
arXiv:hep-th/0401049v4 (2004, revised 2007).
\bibitem{Mukai} S. Mukai,
\href{https://doi.org/10.4171/OWR/2012/43}{Enriques surfaces whose automorphism groups are virtually abelian},
in \emph{Komplexe Analysis}, Oberwolfach Rep. \textbf{9} (2012), report 43, 2619--2621.
\bibitem{Narbonne} F. Narbonne,
\href{https://doi.org/10.69763/polyjmath.1.5}{Polarized products of elliptic curves with complex multiplication and field of moduli $\Q$},
with an appendix by F. Fit\'e and X. Guitart, \emph{Polynesian J. Math.} \textbf{1} (2024), no. 5.
\bibitem{Rizov} J. Rizov,
\href{https://arxiv.org/abs/math/0508018v1}{Complex multiplication for K3 surfaces},
arXiv:math/0508018v1 (2005).
\bibitem{Schutt} M. Sch\"utt, \href{https://arxiv.org/abs/math/0612396v2}{Fields of definition of singular K3 surfaces}, \href{https://doi.org/10.4310/cntp.2007.v1.n2.a2}{\emph{Commun. Number Theory Phys.} \textbf{1} (2007), 307--321}.
\bibitem{Sert} A. S. Sert\"oz, \href{https://arxiv.org/abs/math/0205282v1}{Which singular K3 surfaces cover an Enriques surface}, \href{https://doi.org/10.1090/s0002-9939-04-07666-x}{Proc. Amer. Math. Soc. \textbf{133} (2005), 43--50}. arXiv:math/0205282v1 (2002).
\bibitem{Shimada} I. Shimada, \href{https://arxiv.org/abs/math/0611208v2}{Transcendental lattices and supersingular reduction lattices of a singular K3 surface}, \href{https://doi.org/10.1090/s0002-9947-08-04560-1}{Trans. Amer. Math. Soc. \textbf{361} (2009), 909--949}. arXiv:math/0611208v2 (2007).
\bibitem{ShV} I. Shimada and D. C. Veniani, \href{https://arxiv.org/abs/1902.00229v1}{Enriques involutions on singular K3 surfaces of small discriminants}, \href{https://doi.org/10.2422/2036-2145.201902_004}{\emph{Ann. Sc. Norm. Super. Pisa Cl. Sci.} (5) \textbf{21} (2020), 1667--1701}.
\bibitem{SI} T. Shioda and H. Inose,
\href{https://doi.org/10.1017/CBO9780511569197.010}{On singular K3 surfaces},
in \emph{Complex Analysis and Algebraic Geometry}, Iwanami Shoten, Tokyo (1977), 119--136.
\bibitem{SM} T. Shioda and N. Mitani,
\href{https://doi.org/10.1007/BFb0066163}{Singular abelian surfaces and binary quadratic forms}, in
\emph{Classification of Algebraic Varieties and Compact Complex Manifolds},
Lecture Notes in Math. \textbf{412}, Springer (1974), 259--287.
\bibitem{SV} A. N. Skorobogatov and D. Valloni, \href{https://arxiv.org/abs/2202.08030v1}{Enriques involutions and Brauer classes}, \href{https://doi.org/10.1017/nmj.2022.43}{\emph{Nagoya Math. J.} \textbf{251} (2023), 606--621}.
\bibitem{Valloni} D. Valloni, \href{https://arxiv.org/abs/1804.08763v3}{Complex multiplication and Brauer groups of K3 surfaces}, \href{https://doi.org/10.1016/j.aim.2021.107772}{Adv. Math. \textbf{385} (2021), article 107772}. arXiv:1804.08763v3 (2021).
\bibitem{Voight} J. Voight,
\href{https://jvoight.github.io/articles/quadforms-mcom-fixed-errata-071918.pdf}{Quadratic forms that represent almost the same primes},
\emph{Math. Comp.} \textbf{76} (2007), 1589--1617. Corrected author version.
\end{thebibliography}
\end{document}